\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.04in,top=.95in,bottom=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{RGB}{20,75,102}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Exact Bias Factor for Proxy Adjustment},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cC}{\mathcal C}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\given}{\mid}
\newcommand{\ci}{\mathrel{\perp\!\!\!\perp}}
\allowdisplaybreaks[1]
\title{\vspace{-1.6em}The Exact Bias Factor for Proxy Adjustment}
\author{Ryan Saklad}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
How much can adjusting for a nondifferential measurement of a confounder
change confounding bias? We assume treatment overlap and conditional
exchangeability given a finite ordered confounder. The binary treatment
probability and both potential outcome means are nondecreasing in its
level. For any measurement matrix, the least nonnegative uniform multiplier
is the largest of explicit sums involving at most three rows. Allowing
a repeated row detects strict contraction when the matrix contains zeros.
Under tapered errors the sharp universal bound is two.
For independent repetitions the worst-case factor is raised to the
number of measurements. Yet for each fixed population with distinct
measurement laws the bias decays exponentially. We characterize recovery
when some laws coincide and give a rate under a lower bound on the
frequency of each cause in each arm.
\end{abstract}

\section{An accurate measurement can increase bias}\label{sec:start}

Suppose that a risk factor has three levels, with probabilities
$(.01,.98,.01)$. Treatment probabilities at those levels are $(.1,.5,.5)$.
An outcome occurs exactly at the highest level, whether or not the
individual is treated. A test independently reports the correct level
with probability $.90$ and each other level with probability $.05$.
Without adjustment the treated minus untreated difference is
\[
  r=\frac{.005}{.496}-\frac{.005}{.504}=\frac{5}{31248}.
\]
The true effect $t$ is zero. Compute the same difference within each test
result and average using the population frequencies of the results.
The answer is about $.000249$, a \emph{55\% increase} in bias.
With two independent tests the increase reaches $73\%$. With four tests
the bias falls below its original value.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Number $n$ of tests & 1 & 2 & 4 & 8 & 12 \\
\midrule
Bias ratio in this population & 1.553 & 1.731 & 0.808 & 0.0450 & 0.00218 \\
Supremum over populations & 1.803 & 3.250 & 10.56 & 111.6 & 1178.4 \\
\bottomrule
\end{tabular}
\end{center}

The ratio is the bias after adjustment divided by the bias before it.
The second row keeps the test fixed but allows the population to change
with $n$. More measurements can drive bias to zero in each fixed
population while the supremum of the ratio grows exponentially.
Theorem~\ref{thm:exact} gives the least nonnegative bias multiplier.
Section~\ref{sec:repeats} explains both rows and quantifies the role of
rare confounder levels.

\newpage
\paragraph{Origin of the problem.}
Tan and Syrgkanis \cite{tan2026} describe the CausalSmith framework.
An archived CausalSmith run \cite{causalsmithproxy,causalsmitharchive}
gives the exact criterion for whether adjustment can ever increase
bias. Its argument supplies the reweighting, reduction
to two thresholds, convexity step, adverse populations and a
counterexample to a published tapering claim. We build on that argument
to determine the
least \emph{nonnegative} factor, including strict contraction below one,
derive sharp bounds under column unimodality and tapering in terms of
total variation, and analyze repeated measurements. The proofs below are
self-contained and require no prior results on proxy adjustment.

\section{The exact coefficient}\label{sec:coefficient}

Let $U$ take every value in $\{1,\ldots,k\}$ with positive probability
$\pi_u$. Let $X\in\{0,1\}$ be a treatment, $Y(0),Y(1)\in[0,1]$ the two
potential outcomes and $Y=Y(X)$ the observed outcome. The finite-valued
measurement $C$ has conditional law
\[
   K_u(c)=\Prob(C=c\given U=u),\qquad c\in\cC .
\]
The rows of $K$ are probability vectors. Reports need no ordering.
Our assumptions are
\begin{align*}
  &X\ci Y(x)\given U\quad(x=0,1),\qquad C\ci (X,Y)\given U,\\
  &0<e(u)=\Prob(X=1\given U=u)<1,\\
  &e,\quad g_0,\quad g_1\quad\text{are nondecreasing in }u,
    \qquad g_x(u)=\E[Y(x)\given U=u].
\end{align*}
In particular $g_x(u)=\E[Y\given X=x,U=u]$. Each report of positive
probability occurs in both arms. We omit reports of probability zero.
Write
\begin{equation}\label{eq:contrasts}
\begin{aligned}
 t_x&=\E[Y(x)], & r_x&=\E[Y\given X=x],&
 s_x&=\sum_c\Prob(C=c)\,\E[Y\given X=x,C=c],\\
 t&=t_1-t_0, & r&=r_1-r_0, & s&=s_1-s_0 .
\end{aligned}
\end{equation}
The question concerns the population bias of ordinary standardization
on $C$. All quantities in~\eqref{eq:contrasts} use the same population.

For $i\le j\le h$ with $i<h$ put
\begin{equation}\label{eq:factor}
  T_{ijh}=\sum_{c\in\cC}\frac{K_i(c)K_h(c)}{K_j(c)},\qquad
  \rho(K)=\max_{\substack{i\le j\le h\\ i<h}} T_{ijh}.
\end{equation}
A zero numerator contributes zero even with a zero denominator. A positive
numerator over zero gives $+\infty$. An empty maximum is zero. When $j=i$,
$T_{iih}$ is the probability under $K_h$ of the support of $K_i$.
Similarly $T_{ihh}=K_i(\supp K_h)$. Both are at most one.

\begin{theorem}[Exact bias factor]\label{thm:exact}
Fix a measurement matrix $K$.
Every population satisfying the assumptions has $r\ge t$ and $s\ge t$.
If $\rho(K)<\infty$, then
\begin{equation}\label{eq:upper}
                s-t\le \rho(K)(r-t).
\end{equation}
For every real $b$ with $0\le b<\rho(K)$ there is a population on a finite probability space
with this same $K$, binary potential outcomes and $e(u)\in\{1/3,1/2\}$
such that $r>t$ and $s-t>b(r-t)$.
\end{theorem}

Thus $\rho(K)$ is the least nonnegative uniform multiplier, with infinity denoting
absence of a finite bound. For $k=1$ we have $r=s=t$ and the multiplier
is zero. For $k\ge2$ it is the supremum of $(s-t)/(r-t)$ over
populations with $r>t$. This supremum need not be attained. The two
sign assertions are classical \cite{vanderweele2008,ogburn2013}.
They also justify taking $\min(r,s)$ if both contrasts are available
without sampling error. If $s>r$ and $\rho(K)$ is finite, then
$\rho(K)>1$ and subtraction in~\eqref{eq:upper} gives
\begin{equation}\label{eq:lower}
                  r-t\ \ge\ \frac{s-r}{\rho(K)-1}.
\end{equation}
A small amount of possible amplification can therefore reveal a large
underlying bias when the adjusted contrast exceeds the raw contrast.

\begin{corollary}[When adjustment cannot hurt]\label{cor:safe}
For all such populations $t\le s\le r$ if and only if
$T_{ijh}\le1$ for every \emph{strict} triple $i<j<h$.
\end{corollary}
\begin{proof}
Both terms in~\eqref{eq:factor} with a repeated endpoint are at most one.
Use~\eqref{eq:upper} when $\rho(K)\le1$ and the witness with $b=1$
otherwise.
\end{proof}

This is the qualitative criterion of
\cite{causalsmithproxy,causalsmitharchive}. The strict triples alone
cannot distinguish between no improvement and guaranteed improvement.
For example, every binary confounder passes the criterion
\cite{ogburn2012,pena2020,sjolander2022}. With two levels the exact
factor is the larger of the two probabilities of hitting the other
row's support. If $k\ge2$ and $K$ has full support, $\rho(K)\ge1$,
even for a test whose error probabilities are arbitrarily small.

\begin{proposition}[Zeros in the matrix]\label{prop:support}
The factor is finite exactly when $\{u:K_u(c)>0\}$ is an interval for
each report $c$, allowing the empty set. It is zero exactly when
$K_i$ and $K_h$ have disjoint supports for every $i<h$.
\end{proposition}
\begin{proof}
An infinite summand is precisely a hole in one of the intervals. A report
shared by $i<h$ makes $T_{iih}>0$. If no report is shared then all
numerators in~\eqref{eq:factor} vanish.
\end{proof}

\begin{example}[Erasure and coarsening]\label{ex:erasure}
With probability $\alpha$ a measurement returns a common blank and
otherwise reveals the cause. For $k\ge2$ every triple has sum $\alpha$,
including $\alpha=0$ and $\alpha=1$. In fact $s-t=\alpha(r-t)$, since a
blank leaves the population unchanged and the remaining reports reveal
$U$. A deterministic grouping into intervals instead has factor one
whenever it merges two levels, and zero when it reveals every level.
The resulting attenuation for interval coarsening is consistent with
\cite[Theorem~2]{ogburn2013} and the related dichotomization analysis of
\cite{gabriel2022}.
\end{example}

A grouping can also have infinite factor. Replace the opening test by
a record of whether $U$ equals the middle level, and use
$\pi=(.05,.90,.05)$ with the same $e$ and potential outcomes.
The raw difference is $.025/.48-.025/.52=5/1248$.
Only the group comprising both extremes contributes to adjustment,
giving $s=(5/6-5/14)/10=1/21$. That group
skips the middle level. Even perfect recording of this particular
binary indicator admits no finite relative bound across populations.

\section{Why three rows suffice}\label{sec:proof}

The proof follows the threshold argument of
\cite{causalsmitharchive}. The extra issue is to retain the mass of
shared reports at the two ends. Replacing either mass by one would lose
all strict contraction.

\subsection{A covariance identity for each treatment arm}\label{sec:arm}

Fix $x\in\{0,1\}$ and write $e_1=e$, $e_0=1-e$. Let $q$ be the
distribution of $U$ given $X=x$. Expectations with subscript $q$ refer
to drawing $U$ from $q$, then $C$ from its row of $K$. Write
\[
  w(u)=1/e_x(u),\qquad \sigma=2x-1,\qquad
  f(u)=-\sigma w(u),\qquad g(u)=g_x(u).
\]
Both $f$ and $g$ are nondecreasing. By Bayes' rule
$\pi_u=q_u w(u)/\E_q w$, and the population probability of report $c$
is $\Prob_q(C=c)\E_q[w\given C=c]/\E_q w$. By the independence
assumptions, the mean outcome given $X=x$ and $C=c$ equals
$\E_q[g\given C=c]$. Consequently
\[
 t_x=\frac{\E_q[wg]}{\E_q w},\qquad r_x=\E_q g,\qquad
 s_x=\frac{\E_q[\E_q(w\given C)\E_q(g\given C)]}{\E_q w}.
\]
Subtracting gives
\begin{equation}\label{eq:arm}
 \begin{aligned}
 \sigma(r_x-t_x)\E_q w&=\Cov_q(f,g),\\
 \sigma(s_x-t_x)\E_q w&=\E_q[\Cov_q(f,g\given C)] .
 \end{aligned}
\end{equation}
For any probability vector $p$,
\begin{equation}\label{eq:pairs}
  \Cov_p(f,g)=\sum_{i<h}p_i p_h\,
            \bigl(f(h)-f(i)\bigr)\bigl(g(h)-g(i)\bigr).
\end{equation}
This follows by expanding the right side, or by taking two independent
draws from $p$. The terms are nonnegative, including when $p$ is a
posterior distribution. Summing the two signed biases in
\eqref{eq:arm} after dividing by the respective $\E_q w$ proves both
sign assertions. This is the elementary ordered-variable case of
association \cite{esary1967}.

\subsection{The upper bound}\label{sec:upper}

Assume $\rho(K)<\infty$. By~\eqref{eq:arm} it suffices to bound
$\E_q[\Cov_q(f,g\given C)]$ by $\rho(K)\Cov_q(f,g)$.
Both forms are bilinear and vanish when either argument is constant.
The expansion
\[
 f(u)=f(1)+\sum_{a=1}^{k-1}\bigl(f(a+1)-f(a)\bigr)\ind_{\{u>a\}}
\]
and its counterpart for $g$ reduce the comparison to a pair of upper
thresholds. By symmetry take $f(u)=\ind_{\{u>a\}}$ and
$g(u)=\ind_{\{u>b\}}$ with $1\le a\le b<k$.

Set $L=\{u\le a\}$, $M=\{a<u\le b\}$ and $H=\{u>b\}$.
Let their $q$-probabilities be $\alpha,\beta,\gamma$ and let their
conditional report laws be $A,B,G$, respectively. If $M$ is empty,
omit every term with $\beta$ or $B$. The two disjoint events $L,H$
have probabilities $\alpha,\gamma>0$. Thus
$\Cov_q(f,g)=\alpha\gamma$, and the same computation under each
posterior gives
\begin{equation}\label{eq:cut}
 \frac{\E_q[\Cov_q(f,g\given C)]}{\Cov_q(f,g)}
  =\sum_{c\in S}\frac{A_cG_c}{\alpha A_c+\beta B_c+\gamma G_c},
 \qquad S=\{c:A_cG_c>0\}.
\end{equation}
For $c\in S$ some $i\in L$ and $h\in H$ both produce $c$ with
positive probability. By Proposition~\ref{prop:support} so do $a$,
$b+1$ and every element of $M$. In particular all reciprocals required
below are finite. Convexity of $z\mapsto1/z$ on the positive half-line
bounds~\eqref{eq:cut} by
\begin{equation}\label{eq:jensen}
  \alpha\sum_{c\in S}G_c
   +\beta\sum_{c\in S}\frac{A_cG_c}{B_c}
   +\gamma\sum_{c\in S}A_c .
\end{equation}
For the first sum, every $c\in S$ lies in the support of $K_a$, so
\[
 \sum_{c\in S}G_c
 \le\sum_{h\in H}\frac{q_h}{\gamma}K_h(\supp K_a)
 =\sum_{h\in H}\frac{q_h}{\gamma}T_{aah}\le\rho(K).
\]
The last sum is bounded by the average of $T_{i,b+1,b+1}$ over $i\in L$
with weights $q_i/\alpha$. For the middle sum use convexity once more
for $B_c=\sum_{j\in M}(q_j/\beta)K_j(c)$. Expanding $A_c,G_c$ yields
\[
 \sum_{c\in S}\frac{A_cG_c}{B_c}
 \le \sum_{\substack{i\in L,\ j\in M\\h\in H}}
      \frac{q_i q_j q_h}{\alpha\beta\gamma}
      \sum_{c\in S}\frac{K_i(c)K_h(c)}{K_j(c)}
 \le \rho(K).
\]
The coefficients in~\eqref{eq:jensen} sum to one, proving
\eqref{eq:upper}. The two endpoint bounds also cover $a=b$.

\subsection{Populations approaching the factor}\label{sec:sharp}

For $k=1$ the witness assertion is vacuous. For $k\ge2$ take a maximizing
triple $(i,j,h)$, allowing $T_{ijh}=0$. The following
construction extends the adverse populations of
\cite{causalsmitharchive} to the cases $j=i$ and $j=h$. For $0<\theta<1$
give the treated population the law $q_u=z_u/\sum_v z_v$, with
\[
 z_u=\begin{cases}
 1 & u=j,\\
 \theta & u\in\{i,h\}\setminus\{j\},\\
 \theta^2 & \text{otherwise}.
 \end{cases}
 \qquad
 e(u)=\begin{cases}1/3&u\le i,\\1/2&u>i.\end{cases}
\]
Take $Y(1)=\ind_{\{U\ge h\}}$ and $Y(0)=0$. To realize these choices
take the population law proportional to $q_u/e(u)$, draw $X$ with
probability $e(U)$, and draw $C$ independently given $U$ with law $K_U$.
This gives a probability law on $\{1,\ldots,k\}\times\{0,1\}\times\cC$
satisfying every assumption.

The control arm contributes zero. In the treated arm $f$ is a constant
plus $\ind_{\{u>i\}}$, so~\eqref{eq:cut} applies with $a=i$, $b=h-1$
and $r-t>0$. In that formula the mass of $i$ within $L$ tends to one,
as does that of $h$ within $H$. Hence $A_c\to K_i(c)$ and
$G_c\to K_h(c)$. The denominator tends to $K_j(c)$ because $q_j\to1$.
For every $c$ with $K_i(c)K_h(c)>0$ the summand tends to the
corresponding term in $T_{ijh}$, including divergence if $K_j(c)=0$.
All other summands are nonnegative. The lower limit of $(s-t)/(r-t)$
is therefore at least $T_{ijh}$. This proves the witness assertion and
completes the proof of Theorem~\ref{thm:exact}.\hfill$\square$

\paragraph{Interpretation of the triples.}
If $K_i$ and $K_h$ are both absolutely continuous with respect to $K_j$,
then $T_{ijh}-1$ is the covariance under $K_j$ of the likelihood ratios
$K_i/K_j$ and $K_h/K_j$. Equivalently, it is the $\chi^2$-codivergence
of Derumigny and Schmidt-Hieber \cite[Section~2]{derumigny2024}.
Positively correlated evidence for opposite ends of the scale makes
amplification possible. Outside this domination assumption a report
possible at just one end need not contribute at all. Formula
\eqref{eq:factor} keeps this distinction, which matters even for an
erasure channel.

\section{Ordered reports and tapering}\label{sec:taper}

Two conditions on $K$ have quite different implications. The first uses
ordered likelihood ratios. The second requires the distribution to taper
away from a most likely value.

\begin{proposition}[Monotone likelihood ratios]\label{prop:tp}
Suppose the reports can be ordered so that, for all $u<v$ and $c<d$,
\[
             K_u(c)K_v(d)\ge K_u(d)K_v(c).
\]
Then $\rho(K)\le1$.
\end{proposition}
\begin{proof}
Fix $i<j<h$. If a report $c$ is possible at $i$ and $h$ but missing at
$j$, take any $d$ with $K_j(d)>0$. For $d<c$ the minor on rows $i,j$
is negative, and for $d>c$ the minor on rows $j,h$ is negative.
Thus the sum defining $T_{ijh}$ is supported on $\supp K_j$.
There $K_i/K_j$ is nonincreasing and $K_h/K_j$ is nondecreasing.
Their covariance under $K_j$ is nonpositive by~\eqref{eq:pairs}, and
each mean is at most one. This gives $T_{ijh}\le1$. Apply
Corollary~\ref{cor:safe}.
\end{proof}

This is a finite version of a sufficient condition studied by Zhang and
Lee \cite[Theorem~1]{zhang2025}. The displayed minor condition is total
positivity of order two. Tapering alone does not imply it.

\begin{theorem}[Unimodal report probabilities]\label{thm:taper}
Suppose each column is unimodal in the sense that
\begin{equation}\label{eq:unimodal}
             K_j(c)\ge\min\{K_i(c),K_h(c)\}
             \quad(i<j<h,\ c\in\cC).
\end{equation}
Write $D=\max_{i<h}\TV(K_i,K_h)$, where
$\TV(p,q)=\frac12\sum_c|p(c)-q(c)|$ and an empty maximum is zero.
Then $\rho(K)\le1+D$ and $\rho(K)<2$. The first bound is sharp at each
$D\in[0,1)$, and two is the least universal upper bound even for positive
symmetric matrices tapered along rows and columns.
\end{theorem}
\begin{proof}
For any triple a term with positive numerator satisfies
\[
 \frac{K_i(c)K_h(c)}{K_j(c)}\le\max\{K_i(c),K_h(c)\}.
\]
This includes the repeated endpoints. Summing gives
$T_{ijh}\le1+\TV(K_i,K_h)$. If the rows overlap, the total variation is
strictly less than one. Otherwise $T_{ijh}=0$. There are finitely many
triples.

For a given $D\in[0,1)$ set $b=(1-D)/2$ and $a=(1+D)/2$. The matrix
\[
             \begin{pmatrix}
                a&0&b\\ b&D&b\\ b&0&a
             \end{pmatrix}
\]
satisfies~\eqref{eq:unimodal}. All three pairwise total variations are
$D$ and $T_{123}=2a=1+D$. This example uses only column unimodality.

For the universal bound, take $k\ge3$ reports, diagonal entries
$1/k\le d<1$ and all off-diagonal entries $p=(1-d)/(k-1)$. Every
strict triple has the same sum. Since the repeated endpoints give one,
\begin{equation}\label{eq:symmetric}
 \rho(K)=2d+\frac{p^2}{d}+(k-3)p
        =1+\frac{(d-p)^2}{d}.
\end{equation}
At fixed $k$ this tends to two as $d\uparrow1$.
At $d=1$ the factor is zero by Proposition~\ref{prop:support}.
\end{proof}

\paragraph{Which tapering condition?}
When the labels of reports and causes agree, call the errors tapered
if entries in each row and column are nonincreasing in both directions
away from the diagonal, \emph{including} the comparison with the diagonal.
This implies~\eqref{eq:unimodal} using just the columns. We follow
the verbal definition of \cite[p.~242]{ogburn2013} and the explicit
diagonal comparisons in \cite[Section~2]{pena2021} and
\cite[Assumption~6]{zhang2025}. The strict index ranges in the printed inequalities
on p.~242 of \cite{ogburn2013} omit those comparisons. With that weaker
literal reading there is no universal bound. For $0<\eta<1/3$ take
$K_1=K_3=(\eta,1-2\eta,\eta)$ and
$K_2=((1-\eta)/2,\eta,(1-\eta)/2)$. All the off-diagonal comparisons
hold in both directions, yet $T_{123}\ge(1-2\eta)^2/\eta$.

\newpage
\begin{example}[A tapered counterexample]\label{ex:prior}
Take the three-level matrix in~\eqref{eq:symmetric} with $d=1/2$ and
$p=1/4$. Zhang and Lee \cite[preprint, Example~G.5]{zhang2025} use this
matrix to show that tapering does not imply monotone likelihood ratios.
The CausalSmith run \cite{causalsmithproxy,causalsmitharchive} turns this
observation into a causal counterexample, taking
\[
   \pi=(2,14,1)/17,\quad e=(1/4,1/2,1/2),\quad
   Y(1)=\ind_{\{U=3\}},\quad Y(0)=0.
\]
Draw the report independently of treatment conditional on $U$.
The treated distribution is $(1,14,1)/16$. Report probabilities in the
population are $(19,31,18)/68$, and the three treated conditional
outcome means are $(1/17,1/30,2/17)$. Hence
\[
  t=\frac1{17},\qquad r=\frac1{16},\qquad
  s=\frac{2177}{34680}=\frac1{16}+\frac{19}{69360}.
\]
Although every entry of $K$ is positive and the matrix tapers in both
directions, $s>r$. The exact factor is $9/8$.
\end{example}

The strict inequality persists with all outcome cells positive. Flipping
each potential outcome independently with probability $\varepsilon\in(0,1/2)$
multiplies all three contrasts by $1-2\varepsilon$.
This example contradicts the claimed ordering for average effects
on the difference scale in \cite[Theorem~1]{ogburn2013} and
\cite[Theorems~1--2]{pena2021}. Since the control mean is constant, the
upper comparison for the treated mean also fails. The proof of Lemma~A4 in \cite[Supplement, Lemma~4]{ogburn2013}
uses monotonicity of the treatment probability given the report. Here
the probabilities are $(17/38,15/31,17/36)$, decreasing at the last
step. The final sign argument for Lemma~14 of \cite[p.~239]{pena2021}
uses ordered minors that need not be nonnegative. For rows $1,2$ and
columns $2,3$ the minor is
$(1/4)^2-(1/4)(1/2)=-1/16$.
The implication from tapering to an increasing distribution of the
\emph{report given the cause} in \cite[Proposition~5]{zhang2025}
runs in the other direction and is consistent with the example.
The signs relative to the truth and the interval coarsening result
remain intact.

The example also contradicts the ordering under weak pinpointability
in L.~Zhang et al.\ \cite[Theorem~2, p.~4]{zhang2022}. Take their
measured confounders $\mathbf X_C$ constant and their noisy measurement
$U'=C$. The measurement is tapered and nondifferential, and both the
propensity and the outcome mean in each arm are nondecreasing in $U$.
In their notation,
$\mathrm{ATE}_{\text{true}}=t<\mathrm{ATE}_{\text{conf}}=r<\mathrm{ATE}_{\text{cov}}=s$,
so the last contrast lies outside the asserted interval.
Their Theorem~1 assumes that the measured covariates determine $U$
exactly and is unaffected.

\section{Repeated measurements}\label{sec:repeats}

Let $C^{(n)}=(C_1,\ldots,C_n)$ be a vector of reports. Conditional on
$U$ the reports are independent with common row $K_U$, and the entire
vector is independent of $(X,Y)$ given $U$. Denote the resulting matrix
by $K^{(n)}$ and write $s^{(n)}$ for standardization on the vector.

\begin{theorem}[Worst-case bias under repetition]\label{thm:product}
For every integer $n\ge1$,
\[
                      \rho(K^{(n)})=\rho(K)^n .
\]
\end{theorem}
\begin{proof}
Fix a triple and write $S=\supp K_i\cap\supp K_h$.
Only words in $S^n$ can contribute. If $S$ is empty both triple sums
are zero. If $S$ contains a report missing from the middle row, its
constant word makes the repeated sum infinite. Otherwise every relevant
denominator is positive, and
\[
 T_{ijh}(K^{(n)})=
 \sum_{v\in S^n}\prod_{\ell=1}^{n}
      \frac{K_i(v_\ell)K_h(v_\ell)}{K_j(v_\ell)}
       = T_{ijh}(K)^n .
\]
The maximum commutes with a positive integer power.
\end{proof}

Under domination by the middle row, the triple identity is the product
rule for $\chi^2$-codivergence
\cite[Proposition~2.6]{derumigny2024}. Restricting to the intersection
of supports covers the additional cases needed here. Theorem~\ref{thm:exact}
turns this identity into a sharp statement about the population bias.

\begin{theorem}[Bias under a lower bound on arm frequencies]\label{thm:affinity}
Suppose $\Prob(U=u\given X=x)\ge m>0$ for every $x,u$ and let
\[
 a=\max_{i<h}\sum_c\sqrt{K_i(c)K_h(c)}
\]
with empty maximum zero. Then for $n\ge1$
\begin{equation}\label{eq:affinity}
             0\le s^{(n)}-t\le\frac{a^n}{2m}\,(r-t).
\end{equation}
For pairwise distinct rows, $a<1$. Thus the remaining bias is eventually bounded
by any positive multiple of the raw bias, uniformly over
populations with this lower bound, even when $\rho(K)=\infty$.
\end{theorem}

\begin{proof}
Work in one arm, with $q,f,g$ as in~\eqref{eq:arm}. For now use a
single report. Put $D_c=\sum_u q_u K_u(c)$. In a posterior the weight
of $i$ is $q_iK_i(c)/D_c$. Substitution in~\eqref{eq:pairs} shows
that averaging the posterior covariance multiplies the contribution
of pair $i<h$ to the prior covariance by
\begin{equation}\label{eq:ghp}
             B_{ih}(q,K)=\sum_{c:D_c>0}\frac{K_i(c)K_h(c)}{D_c}.
\end{equation}
This is the discrete generalized Henze--Penrose integral of Yasaei
Sekeh, Oselio and Hero \cite[preprint, Eq.~(5)]{sekeh2020}.
The two terms of $D_c$ for these levels alone give
\[
 D_c\ge q_i K_i(c)+q_h K_h(c)
     \ge 2\sqrt{q_iq_h K_i(c)K_h(c)}.
\]
Consequently
\[
 B_{ih}(q,K)
 \le\frac{\sum_c\sqrt{K_i(c)K_h(c)}}{2\sqrt{q_iq_h}}
 \le\frac{a}{2m}.
\]
The numerator is the Bhattacharyya coefficient, also called Hellinger
affinity \cite{bhattacharyya1943,nielsen2014}. For the two product
laws it is the $n$th power of the one-report affinity, by factoring the
sum over words. Since each prior contribution in~\eqref{eq:pairs} is
nonnegative, applying the bound to both arms gives~\eqref{eq:affinity}.
Finally $1-\sum_c\sqrt{K_i(c)K_h(c)}$ is half the sum of the squared
differences of the square roots, positive for distinct rows.
\end{proof}

Every fixed population in our model has such an $m$. The witnesses
in Section~\ref{sec:sharp} make some causes rare \emph{within} a
treatment arm, even though their propensities stay between $1/3$ and
$1/2$. Treatment overlap alone therefore cannot replace the lower
bound in Theorem~\ref{thm:affinity}. If $r=t$,~\eqref{eq:affinity}
also gives $s^{(n)}=t$ for every $n$, without a distinctness assumption.

\paragraph{Checking the opening example.}
In the example $m=1/496$ works and
$a=2\sqrt{.90\cdot.05}+.05\approx.4743$.
By~\eqref{eq:symmetric}, $\rho(K)=649/360$. Thus the second row
of the table is $(649/360)^n$, whereas the first row is bounded by
$248a^n$. To compute the first row directly, let $b_u$ be the number
of times the vector reports level $u$, with $\sum_u b_u=n$. For one
particular word with these counts put
\[
 w_u=\pi_u\,18^{b_u}/20^n,\qquad W=\sum_u w_u,\qquad
 E=\sum_u w_u e(u).
\]
The word has probability $W$, with treated mass $E$ and high-level
mass $w_3/2$ in each arm. Its contribution to the ratio is
\[
   \frac{Ww_3}{2r}\left(\frac1E-\frac1{W-E}\right).
\]
Multiply by $n!/(b_1!b_2!b_3!)$ and sum over the counts.
For $n=1$ this gives $s^{(1)}\approx.000248506$. Here and in the table the
calculations use population probabilities, so the changes are unrelated
to the sparsity of an empirical cross-tabulation.

\subsection{What if different causes give the same measurements?}

When two causes have identical rows, more measurements cannot separate
them. They may still be interchangeable for the purpose of adjustment.

\begin{theorem}[Recovery at a fixed population]\label{thm:recovery}
Fix the population and $K$. Then $s^{(n)}\to t$ if and only if every pair
$i<h$ with $K_i=K_h$ satisfies
\begin{equation}\label{eq:recovery}
 e(i)=e(h)\quad\text{or}\quad
 \bigl(g_0(i)=g_0(h)\ \text{and}\ g_1(i)=g_1(h)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
For $K_i\ne K_h$, the proof of Theorem~\ref{thm:affinity} bounds
$B_{ih}(q,K^{(n)})$ by the $n$th power of the affinity of that particular
pair divided by $2\sqrt{q_iq_h}$. This tends to zero.

For $K_i=K_h$, put $P=K_i^{(n)}=K_h^{(n)}$ and
$D=\sum_u q_u K_u^{(n)}$. Then $P$ is supported on $\supp D$ and
\[
 B_{ih}(q,K^{(n)})
  =\sum_{v:D_v>0}\frac{P_v^2}{D_v}
  =1+\sum_{v:D_v>0}\frac{(P_v-D_v)^2}{D_v}
  \ge 1 .
\]
Thus any strictly positive contribution of this pair in~\eqref{eq:pairs}
persists after every number of measurements. The two arms add with
nonnegative signs in~\eqref{eq:arm}. In each arm $q_iq_h>0$ and
$f(i)=f(h)$ exactly when $e(i)=e(h)$. Hence a pair with identical
rows contributes zero in both arms exactly under~\eqref{eq:recovery}.
There are finitely many pairs.
\end{proof}

A related view comes from Doob's posterior consistency theorem
\cite{doob1949,miller2018}. Treat the distinct rows as the parameter
values. The parameter space is finite, the laws are identifiable and
the prior on the rows has full support in each arm. On an infinite
sequence of conditionally independent reports the posterior therefore
concentrates on the correct row. Within a row the posterior proportions
remain equal to their prior proportions. Theorem~\ref{thm:recovery}
identifies exactly when that remaining ambiguity can matter for bias.
Its proof uses only the law of each finite report vector, with no
condition on how the vectors at different lengths are coupled.

\section{Connections and scope}\label{sec:scope}

\paragraph{Misclassification and identification.}
The partial loss of confounding control under measurement error has a
long history \cite{greenland1980,greenlandrobins1985,savitzbaron1989,brenner1993};
see also \cite{carroll2006} for a general treatment of measurement error
and misclassification in nonlinear models.
For binary variables, \cite{ogburn2012,pena2020,sjolander2022} study
attenuation, observed monotonicity and dependence on measurement
accuracy. Nab et al.\ \cite{nab2020} derive bias formulas for a fixed model
with binary misclassification and a continuous outcome. For ordered variables, \cite{ogburn2013,pena2021,zhang2025}
give results involving properties of the measurement and of the
population. Here the quantifier over populations is essential.
It makes the sharp factor a function of the measurement law alone.

Knowing $K$ may also permit correction by inversion, and suitably
structured multiple proxies can identify causal effects
\cite{kuroki2014,miao2017,miao2018}. We analyze the common operation
of stratifying on the recorded values. The resulting bias can be
nonzero even for an invertible $K$. Neither the argument nor the
examples supply a way to learn $K$ from the observed data.

\paragraph{Positive dependence.}
The CausalSmith archive \cite{causalsmitharchive} gives an equivalent formulation
of Corollary~\ref{cor:safe}.
Draw $C$ under $q$ and then draw $U',U''$ independently from the
posterior given $C$. The law of total covariance gives
\[
  \Cov(f(U'),g(U''))=\Cov_q(f,g)-\E_q[\Cov_q(f,g\given C)].
\]
Hence the qualitative condition says that for every positive $q$ this
exchangeable pair is positively quadrant dependent, meaning that
indicators of upper sets in the two coordinates have nonnegative
covariance \cite{lehmann1966}. Sufficiency follows by the threshold
expansion. Necessity follows since any failing threshold comparison
for a given $q$ is realized by the propensity and outcomes of
Section~\ref{sec:sharp} with those thresholds and that treated law.
For related dependence tests on exchangeable sequences see
\cite{burton1992}. The quantitative comparison here asks how much
covariance remains \emph{within} the posterior.

\paragraph{Two priors and one experiment.}
Kartik, Lee and Suen \cite[Theorem~1 and discussion]{kartik2021}
study one observer's expectation of another observer's posterior mean.
In the treated arm their two priors can be taken as $\pi$ and $q$.
They are ordered by likelihood ratio since $q_u/\pi_u$ is proportional
to $e(u)$. For an increasing payoff $g_1$ the second observer's prior
mean is $r_1$, and the first observer's expectation of the second's
posterior mean is $s_1$. Their distinction between moving toward the
first mean and stopping short of it separates the two bias comparisons.
Indeed, any two strictly positive priors so ordered can be realized by
choosing $e(u)$ to be a sufficiently small positive multiple of
$q_u/\pi_u$. Our criterion compares an arbitrary experiment with no
signal, uniformly over these priors and bounded increasing payoffs.

\paragraph{Rates and limitations.}
Chernoff information governs asymptotic classification error
\cite{chernoff1952,leang1997,westover2008}. Here either difference
in~\eqref{eq:pairs} can vanish even for a pair that is hard to classify.
We claim no optimal exponent in~\eqref{eq:affinity}. Using~\eqref{eq:lower}
with estimated contrasts or a calibrated $K$ would require uncertainty
bounds, particularly near zeros in middle rows \cite{causalsmitharchive}.

\paragraph{Formal verification.}
The Lean~4 proofs use the model in Section~\ref{sec:coefficient}.
They establish the exact factor and its sharpness with binary outcomes
(Theorem~\ref{thm:exact}), the safety and support criteria, the erasure
identity and the bounds for monotone likelihood ratios and unimodal
columns. For repeated measurements they give the worst-case factor in
Theorem~\ref{thm:product}, the exponential bound in
Theorem~\ref{thm:affinity} and the recovery criterion in
Theorem~\ref{thm:recovery}. The last result applies separately to
each arm, including the empty report at $n=0$. The adjusted difference
in the opening example is verified to lie within $0.000005$ of
$0.00025$ for one measurement. The remaining table entries and
Example~\ref{ex:prior} were checked separately by rational arithmetic.

\paragraph{Use of AI.}
Ryan Saklad directed the research. Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon
contributed to the mathematical arguments, extensions, source checks,
literature review, Lean formalization, numerical calculations and
writing of this manuscript.

\end{document}